\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}

\newcommand{\E}{\mathbb{E}}

\newtheorem{proposition}[theorem]{Proposition}
\title{How many pigeons make a refutation cheap?\\
\large A coefficient-mass dichotomy for the plain pigeonhole principle}
\author{John Tripodo}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Potechin and Zhang asked how the minimum total coefficient size of a
Nullstellensatz refutation of the pigeonhole principle changes as one
increases the number $m$ of pigeons beyond $n+1$ for $n$ holes or adds functionality
axioms. For the complete unary encoding with real coefficients, we prove
that without functionality the mass is exponential in $n$ at every bounded ratio $m/n>1$, but
subexponential whenever $m/n\to\infty$. The lower bound comes from a signed
measure on strings: deleting a row preserves its constraint bounds, while
restoring that row amplifies its total mass. For the upper bound, coupled
interpolating masks charge every residual to a genuine same-hole collision
on the full Boolean cube. At $m=2n$ the plain mass is at least
$\exp(0.149n-8)$, whereas adding the within-row functionality axioms
reduces it to $O(n^{5/2})$. With functionality and $m=\Theta(n)$, the
mass is polynomial exactly when $(2n-m)_+=O(\sqrt{n\log n})$; above any
fixed ratio larger than two it is of order $n^2$. The threshold for polynomial mass on the
full cube \emph{without} functionality remains open.
The principal results are also verified in Lean.
\end{abstract}

\section{Setting and results}

The board has variables $x_{ij}$ ($i\in[m]$ pigeons, $j\in[n]$ holes),
$m>n\ge1$. The \emph{plain} sources are the cubes
$E_i=\{\neg x_{i1},\dots,\neg x_{in}\}$ (pigeon $i$ is in no hole) and
$K_{ii'j}=\{x_{ij},x_{i'j}\}$ ($i\ne i'$). A \emph{weakening} of a source is a
consistent cube containing it. Identify a cube with its indicator function on
$\{0,1\}^{mn}$.

\begin{definition}
$T(m,n)$ is the least $\sum_k|c_k|$ over finite identities
$1=\sum_kc_kC_k$, holding at every point of $\{0,1\}^{mn}$, with real $c_k$
and each $C_k$ a weakening of some plain source.
\end{definition}

This is the twin-literal, real-coefficient Nullstellensatz mass in
Potechin--Zhang~\cite[Defs.~5--9 and Rem.~10]{PZ}: a monomial is a product
of literals, a weakening is its product with a source, and the Boolean and
twin-variable identities vanish pointwise. Conversely any such pointwise
equality lifts modulo the Boolean and twin relations, whose multipliers are
uncharged. It is not a monomial count, a bit-size estimate, a circuit lower bound or a claim about
$\mathrm P$ versus $\mathrm{NP}$.

Such identities exist because every assignment belongs to some source cube. Pigeons may
occupy several holes: there is no within-row clause.

\begin{theorem}[An explicit lower bound]\label{thm:main}
For all $n\ge1$ and $n<m\le2n$, $T(m,n)\ge e^{0.149\,n-8}$.
\end{theorem}

\begin{theorem}[Every fixed ratio]\label{thm:fixed}
For every $C>1$ there are $\alpha_C>0$ and $n_C$ such that
$T(m,n)\ge e^{\alpha_Cn}$ for all $n\ge n_C$ and $n<m\le Cn$.
\end{theorem}

\begin{theorem}[All ratios]\label{thm:growing}
There is an absolute $\alpha>0$ such that $\log T(m,n)\ge\alpha\bigl(n^2/m+\log
n\bigr)$ for all $n\ge2$ and $m>n$. In particular polynomial mass requires
$m=\Omega(n^2/\log n)$.
\end{theorem}

\begin{proposition}[Upper bound]\label{prop:upper}
$T(m,n)\le2^{5(n+1)}$ for all $m>n\ge1$.
\end{proposition}
\begin{proof}
Potechin and Zhang~\cite[Thm.~2]{PZ} give a Nullstellensatz proof of the
pigeonhole principle with $n+1$ pigeons (pigeon axioms ``pigeon $i$ is in at
least one hole'' and hole axioms $x_{i_1j}x_{i_2j}$, no functionality) of total
coefficient size at most $2^{5(n+1)}$, where the total is the sum, over
axioms, of the coefficient magnitudes of the multiplier written in
monomials~\cite[Defs.~7--9, Rem.~10]{PZ}. Expanding each multiplier into
monomials and multiplying by its axiom writes $1$, pointwise on the Boolean
cube, as a combination of weakenings of plain sources (a monomial is a
literal cube; inconsistent products vanish) with the same total, so
$T(n+1,n)\le2^{5(n+1)}$. A refutation for $n+1$ pigeons is also one for
$m\ge n+1$ pigeons, so $T(m,n)\le T(n+1,n)$.
\end{proof}

\begin{corollary}[Exact exponential order]\label{cor:order}
For every fixed $C>1$, $T(m,n)=e^{\Theta_C(n)}$ uniformly for $n<m\le Cn$.
\end{corollary}

\begin{corollary}[Plain versus functional]\label{cor:sep}
Let $T_F(m,n)$ be the same minimum when the sources also include the
within-row pairs $\{x_{ij},x_{ij'}\}$, $j\ne j'$. Proposition~\ref{prop:func} gives
$T_F(2n,n)\le3n^3\bigl(\frac{\sqrt\pi}{2\sqrt{n-1}}+\frac1{2(n-1)}\bigr)$
for $n\ge2$. Hence
\[
\frac{T(2n,n)}{T_F(2n,n)}\ge e^{0.149n-O(\log n)},
\]
and for every fixed $c\ge2$ the ratio at $m=\lceil cn\rceil$ is
$e^{\Omega_c(n)}$ by Theorem~\ref{thm:fixed} and monotonicity of $T_F$ in $m$. Corollary~\ref{cor:functional-window} locates the functional polynomial threshold more precisely.
\end{corollary}

\begin{theorem}[Many pigeons]\label{thm:sub}
If $m/n\to\infty$, then $\log T(m,n)=o(n)$. More quantitatively, for every
fixed $\epsilon>0$ and $m\ge n^{1+\epsilon}$,
\[
  \log T(m,n)=O_\epsilon\!\left(\frac{n\log\log n}{\log n}\right).
\]
\end{theorem}
\noindent Together Theorem~\ref{thm:sub} and Corollary~\ref{cor:order}
characterize subexponential mass: along any sequence with $n\to\infty$,
it occurs if and only if $m/n\to\infty$. Indeed a sequence not tending to
infinity has a bounded-ratio subsequence.

\paragraph{What changes from one extra pigeon?}
Potechin and Zhang established exponential mass for $n+1$ pigeons, and
asked explicitly for a lower bound with extra pigeons and for the effect of
functionality~\cite[Sec.~4, Question~1]{PZ}. Ignoring extra rows extends
their upper bound but not their lower bound. Here we determine the
exponential-versus-subexponential division for the plain encoding and
separate the two encodings at positive linear surplus. We do not determine
the precise growing-ratio rate or a sufficient condition for polynomial
plain mass. The proof never assumes a plain row occupies at most one hole.
Signed duals use a restricted support to witness a lower bound; the upper
bound must work on \emph{every} board.

\section{Duals, calibrated blocks and the row-deletion lift}

\begin{lemma}[Dual bound]\label{lem:dual}
Let $\Lambda$ be a real function on $\{0,1\}^{mn}$ with
$|\Lambda(C)|:=|\sum_x\Lambda(x)C(x)|\le1$ for every weakening $C$ of every
plain source. Then $T(m,n)\ge\Lambda(1)$.
\end{lemma}
\begin{proof}
Pair the identity with $\Lambda$: $\Lambda(1)=\sum_kc_k\Lambda(C_k)\le
\sum_k|c_k|$.
\end{proof}

\paragraph{Strings.} A board in which every hole holds at most one pigeon
(\emph{column capacity}) is a string $a\in\{0,1,\dots,m\}^n$: $a_j=0$ if hole
$j$ is empty and $a_j=i$ if pigeon $i$ is its only occupant. Restricted to
strings, a literal cube is a product over holes of an \emph{allowed set} of
one of three forms: empty; a singleton $\{i\}$ with $i\ge1$; or
$\{0,1,\dots,m\}\setminus B$ for a set $B$ of pigeons (a ``co-set''; it
always contains $0$). Write $p(a)$ for the number of distinct nonzero letters
of $a$.

\begin{definition}
A \emph{block} on $R$ labels and $s$ columns is a real function $\nu$ on
$\{0,\dots,R\}^s$. It is \emph{calibrated} if $\sum_a\nu(a)=1$ and
$|\sum_{a\in F_1\times\dots\times F_s}\nu(a)|\le1$ for all allowed sets
$F_1,\dots,F_s$ over the labels $\{0,\dots,R\}$. Put
$P_\nu(x)=\sum_a\nu(a)x^{s-p(a)}$ and $h_\nu=\sum_a\nu(a)p(a)=s-P_\nu'(1)$.
\end{definition}

\begin{lemma}[Row-deletion lift]\label{lem:lift}
Let $\nu$ be a calibrated block, $k\ge0$ even, $ks\le n$ and $kR\le m-1$.
There is $\Lambda$ supported on strings, satisfying the hypothesis of
Lemma~\ref{lem:dual}, with
\begin{equation}\label{eq:value}
\Lambda(1)=m\int_0^1x^{m-1-ks}P_\nu(x)^k\,dx .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The law $L$ on $m-1$ pigeons.} For strings $b$ over $\{0,\dots,m-1\}$
let $L(b)$ be the average, over all ordered injections $\iota$ of $k$
disjoint copies of $[R]$ into $[m-1]$, of $\prod_{g=1}^k\nu(b^{(g)})$, where
columns $(g-1)s+1,\dots,gs$ form group $g$, $b^{(g)}$ is the restriction of
$b$ to group $g$ read through the $g$-th copy of $\iota$ (the factor is $0$ if
the restriction uses a pigeon outside that copy), and all columns after $ks$
must be $0$. A cube restricted to group $g$ and pulled back through $\iota$
is again a product of allowed sets of the three forms (a singleton outside the
copy becomes empty), so by calibration each factor has absolute pairing at
most $1$; averaging over $\iota$ keeps $|L(C)|\le1$ for every cube $C$, and
$L(1)=1$. $L$ is invariant under permutations of pigeons, and since copies are
disjoint, $p$ is additive over groups.

\emph{The lift to $m$ pigeons.} The \emph{pattern} of a string records which
columns are $0$ and which nonzero columns carry equal letters. By pigeon
symmetry $L(b)=w(\pi)$ depends only on the pattern $\pi$ of $b$. Define
$\Lambda(a)=w(\pi(a))$ for strings $a$ over $\{0,\dots,m\}$ (well defined,
since $p(a)\le n\le m-1$ so every pattern occurs over $m-1$ pigeons) and
$\Lambda=0$ off strings. Collision weakenings vanish on strings, so they pair
to $0$. A weakening $C\supseteq E_i$ is zero unless pigeon $i$ is absent; on
such strings, deleting pigeon $i$ is a pattern-preserving bijection onto
strings over $m-1$ pigeons, and the remaining literals of $C$ form a cube
$C'$ there, so $\Lambda(C)=L(C')\in[-1,1]$.

\emph{The value.} A pattern with $p$ distinct letters has $(m)_p$ strings over
$m$ pigeons and $(m-1)_p$ over $m-1$, ratio $m/(m-p)$. Hence, using
$\frac{m}{m-p}=m\int_0^1x^{m-1-p}dx$, additivity of $p$, and that all columns
beyond $ks$ are $0$,
\[
\Lambda(1)=\E_L\Bigl[\frac{m}{m-p}\Bigr]
=m\int_0^1x^{m-1-ks}\prod_{g=1}^k\E_\nu\bigl[x^{s-p}\bigr]dx
=m\int_0^1x^{m-1-ks}P_\nu(x)^kdx .\qedhere
\]
\end{proof}

Because $k$ is even, the integrand in~\eqref{eq:value} is nonnegative on
$[0,1]$, so any subinterval gives a lower bound.

\section{Proof of Theorem~\ref{thm:main}}

\begin{lemma}[A rational block]\label{lem:six}
Let $R=6$, $s=3$, and give each string the weight determined by the multiset
of multiplicities of its nonzero letters: $\emptyset\mapsto-1$,
$\{1\}\mapsto\frac13$, $\{2\}\mapsto\frac13$, $\{3\}\mapsto0$,
$\{1,1\}\mapsto-\frac15$, $\{1,2\}\mapsto-\frac2{15}$,
$\{1,1,1\}\mapsto\frac16$. This block is calibrated, and
$P(x)=20-30x+12x^2-x^3$, $h=12$.
\end{lemma}
\begin{proof}
The masses by $p=0,1,2,3$ are $-1,12,-30,20$, giving the total $1$, $P$ and
$h$. Here is a short reproducible integer verification of calibration. Write $D$ for
$\{0,\ldots,6\}$ and $w(i,j,k)$ for 30 times the displayed weight.
An allowed set is empty (type E), a singleton nonzero label (S), or a subset
containing zero (C). For fixed allowed $A,B$ compute
$g_k=\sum_{i\in A,j\in B}w(i,j,k)$. The extreme sums over the third set
are exactly
\[
 \min\{0,\min_{k>0}g_k,g_0+\textstyle\sum_{k>0}\min(g_k,0)\},\qquad
 \max\{0,\max_{k>0}g_k,g_0+\textstyle\sum_{k>0}\max(g_k,0)\}.
\]
The following pseudocode and its extrema suffice to check the entire table;
it does not depend on an external program or a random sample.
\begin{verbatim}
sets = [empty] + [{i} for i=1..6] + [{0} union U for U subset {1..6}]
for A in sets, B in sets:
    g = [sum(w(i,j,k) for i in A for j in B) for k=0..6]
    apply the two displayed formulas; group by unordered pair of types
\end{verbatim}
\begin{center}\begin{tabular}{lrrrrrr}
Types&CC&CE&CS&EE&ES&SS\\\hline
Label-and-swap orbits&50&7&12&1&1&2\\
Minimum&$-30$&0&$-30$&0&0&$-14$\\
Maximum&30&0&30&0&0&14
\end{tabular}\end{center}
For instance a pair of C sets is determined, up to exchanging the two
columns and permuting labels, by the four counts of nonzero labels in its
four membership classes. Thus a mere 73 unordered pair orbits suffice.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If a refutation uses only the sources of $m$ pigeons, it is also one for any
$m'\ge m$ pigeons, so $T(m,n)\ge T(2n,n)$ for $m\le2n$. Let $m=2n$ and
$k=2\lfloor(2n-1)/12\rfloor$, so $k$ is even, $6k\le m-1$ and $3k\le n$.
Lemmas~\ref{lem:dual}, \ref{lem:lift} and~\ref{lem:six} give
$T(2n,n)\ge 2n\int_0^1x^aP(x)^kdx$ with $a=2n-1-3k$. On $[0,1]$,
$P'(x)=-30+24x-3x^2<0$, so on $[0.78,0.79]$ we have $P(x)\ge P(0.79)>3.296$
and $x^a\ge0.78^a$. Since $k\ge n/3-13/6$ and $a\le n+5.5$,
\[
\log T(2n,n)\ge\log(0.02\,n)+(n+5.5)\log0.78+\bigl(\tfrac n3-\tfrac{13}6\bigr)
\log3.296\ge0.149\,n-8 .\qedhere
\]
\end{proof}

\begin{table}[htbp]\centering
\begin{tabular}{rrrr}
$n$ & $\log\Lambda(1)$ (exact) & $0.149n-8$ & rate $\log\Lambda(1)/n$\\\hline
48 & 7.23 & $-0.85$ & 0.151\\
96 & 15.18 & 6.30 & 0.158\\
192 & 30.99 & 20.61 & 0.161\\
384 & 62.40 & 49.22 & 0.163
\end{tabular}
\caption{The dual value~\eqref{eq:value} at $m=2n$ for the block of
Lemma~\ref{lem:six}, obtained by rational polynomial integration and rounded for display.}\label{tab:rate}
\end{table}

\section{Signed phase blocks and general ratios}

\paragraph{The phase block.} The construction uses a two-dimensional
phase rotation, analogous to the two-phase mechanism in amplitude
amplification~\cite{Hoyer}; here it generates signed real box weights, not a
quantum algorithm. Fix $R\ge2$, let $v=R^{-1/2}(1,\dots,1)\in\mathbb
C^R$, $V=vv^*$, $Q_r=e_re_r^*$, $Q_B=\sum_{r\in B}Q_r$, $\eta=e^{i\pi/3}$
(so $|1-\eta|=1$), and
\[
U=\eta^{-1}\bigl(I+(\eta-1)V\bigr),\qquad A_0=\eta U,\qquad
A_r=(1-\eta)UQ_r\ (1\le r\le R),
\]
\[
\nu(a)=\operatorname{Re}\langle v,A_{a_1}\cdots A_{a_s}v\rangle .
\]

\begin{lemma}\label{lem:phase}
$\nu$ is calibrated, and $h_\nu=R\bigl(1-\cos(s\omega)\bigr)$ with
$\omega=2\arcsin\bigl(1/(2\sqrt R)\bigr)$.
\end{lemma}
\begin{proof}
$U$ is unitary and $Uv=v$. The box sum is $\operatorname{Re}\langle
v,M_1\cdots M_sv\rangle$ with $M_j=\sum_{x\in F_j}A_x$, and each $M_j$ is a
contraction: $0$ for the empty set; $(1-\eta)UQ_r$, of norm $1$, for a
singleton; and for a co-set, $\eta U+(1-\eta)U(I-Q_B)=U(I+(\eta-1)Q_B)$,
which is unitary (diagonal factor with entries $1$ or $\eta$). So every box is
in $[-1,1]$, and the full box is $\operatorname{Re}\langle v,U^sv\rangle=1$.
By symmetry, $h_\nu=\sum_r\Pr_\nu[r\text{ occurs}]=R\bigl(1-\operatorname{Re}
\langle v,W^sv\rangle\bigr)$ with $W=U(I+(\eta-1)Q_1)$. $W$ preserves the
plane spanned by $v$ and $e_1$; there $\det U=\eta^{-1}$ (eigenvalues $1$ on
$v$ and $\eta^{-1}$ on its orthogonal complement in the plane), and the
second factor has determinant $\eta$, so $\det W=1$. A direct computation
gives $\operatorname{tr}W=2-1/R$. So $W$ is unitary on the plane with
eigenvalues $e^{\pm i\omega}$, $\cos\omega=1-\frac1{2R}$, and
$\langle v,W^sv\rangle=\alpha e^{is\omega}+(1-\alpha)e^{-is\omega}$ with
$\alpha\in[0,1]$, whose real part is $\cos(s\omega)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:growing}}

\begin{lemma}[A polynomial lower bound]\label{lem:onehot}
$T(m,n)\ge n^2$ for all $m>n\ge1$.
\end{lemma}
\begin{proof}
Let $\mu$ make each pigeon's row an independent uniformly random one-hot
vector, and $\Lambda=n^2\mu$. No row is ever empty, so empty-row weakenings
pair to $0$; a weakening of $K_{ii'j}$ has $\mu$-mass at most
$\Pr[x_{ij}=x_{i'j}=1]=n^{-2}$. Apply Lemma~\ref{lem:dual}.
\end{proof}

For a block $\nu$ put $H(t)=\sum_a\nu(a)t^{p(a)}$, so
$P_\nu(x)=x^sH(1/x)$, $H(1)=1$, $H'(1)=h_\nu$, $\deg H\le s$.

\begin{lemma}\label{lem:H}
If $\nu$ is calibrated then $|H(t)|\le1$ for $t\in[0,1]$, and there are
absolute constants $\epsilon_0,A>0$ such that $\log H(1+y)\ge h_\nu y-As^4y^2$
whenever $0\le s^2y\le\epsilon_0$.
\end{lemma}
\begin{proof}
Keep each label of $[R]$ independently with probability $t$ and take the box
in which every column avoids the discarded labels (a co-set in each column).
A string survives iff all its labels are kept, so the expected box sum is
$H(t)$; each box sum is in $[-1,1]$. By Markov's inequality on $[0,1]$
($\|q'\|\le2d^2\|q\|$ for $\deg q\le d$), iterated, $|H^{(j)}(1)|\le(2s^2)^j$;
in particular $|h_\nu|\le2s^2$. By Taylor's formula,
$|H(1+y)-1-h_\nu y|\le e^{2s^2y}-1-2s^2y\le 3s^4y^2$ for $s^2y\le\frac1{10}$.
Writing $H(1+y)=1+v$ with $|v|\le\frac12$ (for small $\epsilon_0$) and using
$\log(1+v)\ge v-v^2$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growing}]
By Lemma~\ref{lem:onehot}, $\log T\ge2\log n$. Let $c=m/n$. If $c<2$, then
it is enough to prove the claim below at $m=2n$, since $T(m,n)\ge T(2n,n)$ and $n^2/m\le n=2(n^2/(2n))$. Thus the qualitative result does not depend on the finite calibration table.
If $c>n/200$, then $n^2/m<200$ and the bound $2\log n$ suffices. So let
$2\le c\le n/200$. Take $s=\lceil8c\rceil$, $R=\lfloor3cs/4\rfloor$ and the
phase block of Lemma~\ref{lem:phase}. Then $8c\le s\le8.5c$, $cs\ge32$,
$\frac{23}{32}cs\le R\le\frac34cs$, hence $3.26<s/\sqrt R<3.45$; and
$1\le\omega\sqrt R\le(1-\frac1{4R})^{-1/2}$ with $R\ge23$, so
$3.26<s\omega<3.5$, $\cos(s\omega)<-0.9$ and $h>1.9R>1.3cs$. Let $k$ be the
largest even integer $\le n/s$. Then $n/s\ge200/8.5$, $ks\ge n-2s\ge0.915n$,
$kh\ge1.3c\cdot ks\ge1.18m$, and $kR\le\frac34m\le m-1$, so
Lemma~\ref{lem:lift} applies. Substituting $x=1/(1+y)$ in~\eqref{eq:value},
\[
\Lambda(1)=m\int_0^\infty\frac{H(1+y)^k}{(1+y)^{m+1}}\,dy ,
\]
with a nonnegative integrand ($k$ even). For large $n$, $kh-m-1\ge0.1m$, and
$m/s^2\ge ck/s\ge k/8.5$. On $y\in[\epsilon/s^2,2\epsilon/s^2]$ with
$2\epsilon\le\epsilon_0$, Lemma~\ref{lem:H} and $\log(1+y)\le y$ give
\[
\log\frac{H(1+y)^k}{(1+y)^{m+1}}\ge(kh-m-1)y-Aks^4y^2
\ge k\Bigl(\frac{0.1\,\epsilon}{8.5}-4A\epsilon^2\Bigr)=:a_0k,
\]
with $a_0>0$ for a fixed small $\epsilon$. The interval has length
$\epsilon/s^2$ and $m\epsilon/s^2\ge\epsilon k/8.5$, so $\log\Lambda(1)\ge
a_0k+\log(\epsilon k/8.5)\ge a_0k/2$ once $k$ is large; and
$k\ge n/s-2\ge n^2/(8.5m)-2$. If $k$ is bounded, $n^2/m$ is bounded and
Lemma~\ref{lem:onehot} suffices. Combining the cases gives the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
When $n<m\le Cn$, Theorem~\ref{thm:growing} gives
$\log T(m,n)\ge\alpha n/C$. No separate asymptotic block criterion is needed.
\end{proof}

\section{The functional transition and its critical window}\label{sec:functional}

Functional sources are the plain ones plus
$\{x_{ij},x_{ij'}\}$, $j\ne j'$.

\begin{proposition}\label{prop:func}
For $m>n\ge1$ and $d=m-n$, $T_F(m,n)\le R\,I(d,n)$, where
$R=m+n\binom m2+m\binom n2$ and $I(d,n)=\int_0^1u^{d-1}(2-u)^n\,du$. In
particular $T_F(2n,n)\le3n^3\bigl(\frac{\sqrt\pi}{2\sqrt{n-1}}+\frac1{2(n-1)}\bigr)$
for $n\ge2$.
\end{proposition}
\begin{proof}
At a board with $S$ ones, $p$ nonempty rows and $z$ empty holes,
$d+z=(S-(n-z))+(m-p)-(S-p)$. Each term is a sum of indicators of weakenings
with coefficient $\pm1$: $m-p=\sum_iE_i$; $S-(n-z)$ counts, in each hole, the
ones after the first, i.e.\ $\sum_j\sum_{a<b}[x_{aj}=x_{bj}=1,\ x_{a'j}=0\
(a'<a)]$, weakenings of collision sources; and $S-p$ is the same count within
rows, weakenings of the within-row sources, with sign $-1$. That is $R$
cubes. Next, $\frac1{d+z}=\int_0^1u^{d-1}u^zdu$ and
$u^z=\sum_{H}(-1)^{|H|}(1-u)^{|H|}E_H$, the sum over sets $H$ of holes, with
$E_H$ the cube ``all holes in $H$ are empty''. So
$\frac1{d+z}=\sum_H(-1)^{|H|}B(d,|H|+1)E_H$, whose absolute coefficients sum
to $\sum_k\binom nkB(d,k+1)=I(d,n)$. As $d+z\ge1$ everywhere, multiplying
the two expansions writes $1$ pointwise; each product of a weakening with the
cube $E_H$ is a weakening or $0$. The mass is at most $R\,I(d,n)$.

At $m=2n$: $R=3n^3-2n^2+2n\le3n^3$, and with $u=1-v$,
$I(n,n)=\int_0^1(1+v)(1-v^2)^{n-1}dv\le\int_0^\infty(1+v)e^{-(n-1)v^2}dv
=\frac{\sqrt\pi}{2\sqrt{n-1}}+\frac1{2(n-1)}$.
\end{proof}

The upper certificate also yields the full functional transition once we complement it
with a different dual. Here $(a)_t=a(a-1)\cdots(a-t+1)$ and $(a)_0=1$.

\begin{lemma}[A matching-domain sandwich]\label{lem:matching-rate}
If $m>n\ge4$ and $d=m-n$, then
\[
 mI(d,n)=\frac{\sum_{j=0}^n\binom mj}{\binom{m-1}{n}}
 \ \le\ T_F(m,n)\ \le\ R I(d,n).
\]
\end{lemma}
\begin{proof}
Give a $t$-edge matching signed weight
\[
 w_t=(-1)^{n-t}2^t/(m-1)_t.
\]
All other assignments have weight zero, so both types of collisions vanish. Condition on row $i$ being empty, in the sense of restricting this signed
measure to its support there. The restriction is the following signed product:
inject the $n$ holes uniformly into the other $m-1$ rows and give each chosen edge
weight $2$ if active, $-1$ if inactive. A specified $t$-edge matching is contained
in that injection with probability $1/(m-1)_t$, giving exactly the stated atom.
A consistent further cube with $p$ positive edges has absolute pairing at most
$2^p/(m-1)_p$: incompatible edges contribute nothing; on compatible injections
each forced negative edge has weight $-1$, and a free edge contributes $2-1=1$.
The ratio is at most one: for $p\le n-1$ all denominator factors are at least two;
for $p=n$, use $(m-1)_n\ge n!\ge2^n$. Thus the signed atoms are feasible even
with functionality. Summing them over $\binom nt(m)_t$ matchings gives
\[
 m\sum_{t=0}^n \binom nt\frac{(-1)^{n-t}2^t}{m-t}
 =m\int_0^1u^{m-n-1}(2-u)^n\,du .
\]
For the quotient, put $u=2v$. Differentiating
$\sum_{j=d}^m\binom mjv^j(1-v)^{m-j}$ gives
$m\binom{m-1}n v^{d-1}(1-v)^n$; evaluation at $v=1/2$ gives the numerator
by symmetry. The upper bound is Proposition~\ref{prop:func}.
\end{proof}

\begin{corollary}[Functional phase diagram]\label{cor:functional-window}
For $m/n\to c\in(1,2)$ the limit $\log T_F(m,n)/n$ equals
$c\log 2-c\log c+(c-1)\log(c-1)>0$. For fixed $\delta>0$ and all
$m\ge (2+\delta)n$, $T_F(m,n)=\Theta_\delta(n^2)$. For $m=\Theta(n)$ let
$k=(2n-m)_+$. Along any such sequence $T_F$ is polynomially bounded
if and only if $k=O(\sqrt{n\log n})$. If $\sqrt{n\log n}\ll k\ll n$,
then $\log T_F\sim k^2/(4n)$.
\end{corollary}
\begin{proof}
For $n<m\le2n$ the binomial sum in Lemma~\ref{lem:matching-rate} is between
$2^{m-1}$ and $2^m$, and both $R/m$ and $m/(m-n)$ are polynomially bounded.
The elementary binomial entropy bounds, using
$\binom{m-1}{n}=((m-n)/m)\binom mn$, therefore yield uniformly
\[
 \log T_F=mD(n/m\Vert1/2)+O(\log n),\qquad
 D(p\Vert1/2)=p\log(2p)+(1-p)\log(2(1-p)).
\]
This gives the fixed-ratio limit. Since $D''(p)=1/(p(1-p))\ge4$,
$D(p\Vert1/2)\ge2(p-1/2)^2$; when $k=o(n)$, Taylor's formula gives
$mD=k^2/(4n)+O(k^3/n^2)$. This proves both critical-window assertions
on the lower side; at $m\ge2n$, ignore extra rows and use Proposition~\ref{prop:func}.
For $d>n$, $u(2-u)\le1$ gives $I(d,n)\le1/(d-n)$.
Ignore rows above $\lceil(2+\delta)n\rceil$ for the $O_\delta(n^2)$ upper
bound; the lower $n^2$ follows from the independent one-hot rows used in
Lemma~\ref{lem:onehot}, since they also satisfy the functionality axioms.
\end{proof}
At $n+1$ pigeons Potechin and Zhang already obtain an exponential lower bound even with functionality~\cite[following Theorem~1]{PZ}. In particular $m/n\to2$ need not mean polynomial mass. The matching-domain
bound does not assert the same upper rate for the plain encoding.

\section{Subexponential mass at every diverging ratio}
We give a full-cube upper bound. If $4\le t\le n$ and
$m\ge(n+1)(4t^2)^t$, we shall prove
\begin{equation}\label{eq:upper}
 \log T(m,n)\le O\bigl(\lceil n/t\rceil+t\log(2t)+\log(2n)\bigr).
\end{equation}
A function has \emph{ordinary mass} at most $A$ if it is a signed linear
combination of literal cube indicators with total absolute coefficient at
most $A$. A \emph{collision expansion} requires, in addition, that each term
contain two positive entries from distinct rows in the same column.
Multiplication by an ordinary expansion of mass $B$ increases either cost by
at most a factor $B$: products are again legitimate cubes, or zero.

\begin{lemma}[Charging active groups]\label{lem:active}
On $q\ge1$ holes, if $q+1$ nonempty disjoint groups each contain at most $K$
rows, the event that every group has a positive entry has a collision
expansion of mass at most $K^2 2^{8q}$.
\end{lemma}
\begin{proof}
At a single hole partition by the first positive row of each of the two
groups. Each of the at most $K^2$ terms is a collision. For $q\ge2$ split the
holes into two nearly equal nonempty sets $L,R$. For each group there are
two disjoint events: a hit on $L$, or no hit on $L$ and a hit on $R$.
For each of the $2^{q+1}$ choices, one half with $q'$ holes has at least
$q'+1$ assigned groups; recurse on any $q'+1$. All remaining no-hit
conditions multiply to a single negative cube; each remaining activity
condition is one minus a negative cube, of ordinary mass at most two.
The total is at most $K^2 2^{2(q+1)+8\lceil q/2\rceil}\le K^2 2^{8q}$.
\end{proof}

Fix $b\ge1$ selected holes of a board with $M$ rows. Sample each row
independently with probability $u$ and let $f(u)$ be the expected indicator
of no hit on these holes in the sampled rows. This is an ordinary expansion
of mass at most one. On a fixed board with $h$ active rows on those holes it
equals $(1-u)^h$. This observation makes interpolation exact at low
occupancy; the following lemma pays for the error everywhere else.
\begin{lemma}[Coupled interpolation]\label{lem:dyadic}
If the finite signed measure $\rho=\sum_i c_i\delta_{u_i}$ on $[0,1]$
annihilates polynomials of degree at most $b$, then
$\sum_i c_i f(u_i)$ has a collision expansion costing at most
$C^b M(M-1)\sum_i|c_i|$ for an absolute $C$.
\end{lemma}
\begin{proof}
For $I=[a,a+s]$ let $P_I$ interpolate $f$ at the $b+1$ equally spaced
nodes of $I$. At any evaluation point of $I$ the sum of the absolute
Lagrange weights is at most $\Lambda_b=(2e)^b$: on rescaling the nodes to
$0,\ldots,b$ each numerator is at most $b^b$, each denominator is
$i!(b-i)!$, and $b!\ge(b/e)^b$.

For a fixed $u\in I$, let $I'$ be either half containing $u$. Couple both
interpolants by labeling each physical row independently as a prefix
(probability $a$), one of $2b$ bins (probability $s/(2b)$ each), or neither.
At grid node $z\in\{0,\ldots,2b\}$, mask the prefix and a uniform $z$-subset
of bins. Conditional on the chosen bins the row selections are independent
with probability $a+sz/(2b)$, so the mean no-hit indicator is precisely the
required $f$. Instead condition on the labels. A prefix hit makes every
node zero. Otherwise, if $j$ bins contain a hit, the conditional no-hit
probability is $(2b-z)_j/(2b)_j$, where $(x)_j$ denotes the falling factorial (the empty product is one).
For $j\le b$ this polynomial has degree at most $b$ in $z$: the parent and
child interpolate it identically. Thus their conditioned difference,
of ordinary mass at most $2\Lambda_b$, may be multiplied by the event
that at least $b+1$ bins are active without any change.

For fixed labels partition this event by its first $b+1$ active bins.
There are at most $2^{2b}$ choices. In each, inactivity of earlier
unselected bins is a single extra negative cube, and
Lemma~\ref{lem:active} supplies a collision expansion of cost
$K^2 2^{8b}$ for the designated bins ($K$ is the largest bin population;
an empty designated bin gives zero). If $Y$ rows lie in the bins, this cost
can use $K^2{\bf1}_{Y\ge2}\le2Y(Y-1)$ in place of $K^2$.
Here $Y$ is binomial with success probability $s$. Averaging over the
labels bounds the collision mass of $P_I(u)-P_{I'}(u)$ by
$4\Lambda_b 2^{10b}M(M-1)s^2$.

Iterate down dyadic halves to $u$ (choose either at a shared endpoint).
The squared lengths sum to $4/3$. The interpolants converge pointwise to
$f(u)$ by continuity and the fixed bound $\Lambda_b$. For a fixed finite
board there are finitely many literal cubes, so their absolutely summable
coefficient series consolidate into a finite real expansion. The common
root interpolant, a polynomial of degree at most $b$, vanishes after
summing against $\rho$. This proves the claimed estimate.
\end{proof}

\paragraph{Removing holes while keeping the original clauses.}
Suppose $n'>b$ holes remain. Choose $0<p\le1/16$. Take the $b+1$
Chebyshev--Lobatto nodes $u_j$ in $[p,1]$ and weights $w_j$ evaluating
polynomials of degree at most $b$ at zero. Their absolute sum is
$W=\cosh(2b\,\mathrm{artanh}\sqrt p)$: the Lagrange weights alternate at
the exterior point, and the shifted degree-$b$ Chebyshev polynomial takes
alternating extrema at the nodes. With $g=\sum_jw_j f(u_j)$, apply
Lemma~\ref{lem:dyadic} to $\delta_0-\sum_jw_j\delta_{u_j}$; since
$f(0)=1$, the residual $1-g$ has collision cost at most $C^bM^2(1+W)$.

Choose an integer $n'-b<M'<M$. On a mask selecting at least $M'$ rows,
use a certificate on any $M'$ selected rows and the $n'-b$ unremoved
holes. Multiplying by the mask makes each reduced empty row a genuinely
empty row, and every same-hole collision remains genuine. The masked
certificate therefore equals the mask at all board assignments. On a
smaller selection, multiply the mask by an optimal certificate on the
current board instead. If its probability is at most $\eta$ at every node,
the expansion of $g$, combined with the residual, gives
\[
 (1-W\eta)T(M,n')\le W T(M',n'-b)+C^bM^2(1+W).
\]
Retaining this fallback is important: a concentration bound alone is not a
pointwise proof.

\begin{proof}[Proof of Theorem~\ref{thm:sub}]
Put $b=\lceil n/t\rceil$, $p=t^{-2}$, and
$M_i=(n+1)(4t^2)^{t-i}$, ignoring extra rows. While $n'>b$ apply the
recurrence to $M=M_i,M'=M_{i+1}$. There are at most $t-1$ stages. At each
node the selected row count is binomial of mean at least $pM_i=4M'$;
the Chernoff lower-tail bound gives $\eta\le e^{-M'/2}$. Also
$\log W\le 3b/t$. Since $M'\ge n+1$, $W\eta<1/2$ for sufficiently
large $n$ and $t\ge4$. At at most $b$ holes finish with the one-surplus
upper bound of Potechin--Zhang, ignoring other rows. Each intermediate
multiplier is at most $2W$, each additive term is bounded by
$2C^b M_0^2(1+W)$, and there are at most $t+1$ summands. Hence
$\log T=O(\log(2t)+t\log(2W)+b+\log M_0)$, giving~\eqref{eq:upper}.

If $m/n\to\infty$, choose $t=t(n)\to\infty$ sufficiently slowly that
$(n+1)(4t^2)^t\le m$ and $t\le\sqrt n$; this works because each fixed
$t$ eventually qualifies. Dividing~\eqref{eq:upper} by $n$ proves the
first assertion. For $m\ge n^{1+\epsilon}$ choose
$t=\lfloor (\epsilon/8)\log n/\log\log n\rfloor$ for sufficiently
large $n$. The row condition holds and the term $b$ gives the claimed
bound.
\end{proof}

\paragraph{What is still open.} The lower bound shows that polynomial mass
requires $m=\Omega(n^2/\log n)$; we have not shown this condition suffices
on the full cube. Even for polynomial surplus there is a substantial gap
between the lower and upper rates. Adding within-row axioms or promising
that columns never collide changes the optimization problem.

\paragraph{Verification and disclosure.}
The principal theorems, including the explicit plain lower bound, the
bounded-ratio dichotomy, the quantitative many-pigeon bound and the
functional phase thresholds, are kernel-checked in Lean~4. The checked
model is the full Boolean board, with a coefficient-budget equivalence
to algebraic Nullstellensatz weakenings; no row-functionality assumption
is used for the plain model. The finite block calibration is checked
by exact integer arithmetic in Lean. The public
\href{https://github.com/jjtripodo-lgtm/proof-complexity-companions/tree/d9142d22608987505ac743992eb9ec3c8de3ac8b/pigeonhole-coefficient-mass/lean}{Lean companion at a fixed revision}
contains a replay script and an axiom audit. It also provides an
asymptotically stronger supplemental exponent $0.162n-15$; the paper
retains the simpler explicit constant in Theorem~\ref{thm:main}.
AI systems assisted the mathematical development, formalization, checks
and writing under human direction. No independent human referee report is claimed.


\begin{thebibliography}{9}
\bibitem{PZ} A.~Potechin and A.~Zhang.
Bounds on the total coefficient size of Nullstellensatz proofs of the
pigeonhole principle. \emph{ICALP 2024}, LIPIcs 297, 117:1--117:20.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2024.117}{doi:10.4230/LIPIcs.ICALP.2024.117}.
\bibitem{Hoyer} P.~H{\o}yer. Arbitrary phases in quantum amplitude amplification.
\emph{Phys. Rev. A} 62 (2000), 052304.
\href{https://doi.org/10.1103/PhysRevA.62.052304}{doi:10.1103/PhysRevA.62.052304}.
\end{thebibliography}
\end{document}